\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1.10in,footskip=24pt]{geometry}
\usepackage{amssymb,booktabs,tikz}
\usepackage[hidelinks,pdfusetitle,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ecc}{\operatorname{ecc}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\avg}{\overline d_C}
\newcommand{\Hp}{H^+}
\makeatletter
\def\@settitle{\begin{center}\normalfont\Large\bfseries\@title\end{center}}
\def\@setauthors{\begingroup\andify\authors
  \begin{center}\normalfont\small\authors\end{center}\endgroup}
\makeatother

\title[Total domination and mean center distance]{Sharp Bounds on Total Domination and Mean Center Distance in Four-Cycle-Free Graphs}
\author{Qirui Zhu}
\author{Jiayuan Wang}
\date{November 27, 2026}

\begin{document}
\begin{abstract}
Written on the Wall II Conjectures 268 and 269 compare the total
domination number with one plus the mean distance between center
vertices. We prove the floor inequality of Conjecture 268. We refute
the ceiling inequality of Conjecture 269 by explicit infinite
families of four-cycle-free planar graphs, one of which is
2-connected and self-centered. A quotient on the edges of a minimum
total dominating set reduces every counterexample to the case in
which its total domination number and radius are both four. This
gives the ceiling inequality for triangle-free and for
minimum-degree-three graphs in the prescribed class. An exact
finite calculation on the resulting neighborhood structure verifies
the strict and sharp bound \(\overline d_C<\gamma_t-29/30\).
It also establishes that the least counterexample order is 170
and classifies the three counterexamples of that order.
\end{abstract}
\maketitle
\pagestyle{plain}
\tableofcontents

\section{Introduction}

For a connected graph \(G\), the center records those vertices of
minimum eccentricity. Their mutual distances, measured in \(G\),
can differ substantially from the mean distance over all vertices.
Bounds for the latter in terms of total domination were studied by
DeLaVi\~na, Pepper, and Waller \cite{avg}. We study the center version
proposed in two entries of \emph{Written on the Wall II}
\cite[Conjectures 268--269]{wow}.

Throughout, graphs are finite, simple, undirected, connected, and
have at least two vertices. Write \(d(u,v)\) for graph distance,
\(\ecc(u)=\max_v d(u,v)\), \(r=\rad(G)=\min_v \ecc(v)\), and
\(C=\{v:\ecc(v)=r\}\). Set
\[
 M=\binom{|C|}{2},\qquad S=\sum_{\{u,v\}\subseteq C}d(u,v),\qquad
 \avg=S/M\quad (M>0).
\]
We use \(\avg=0\) when \(M=0\). A total dominating set contains a
neighbor of every vertex, including each vertex in the set.
Its minimum size is \(\gamma_t\) \cite{cdh}.

Both conjectures were announced on February 23, 2007. Conjecture 268
asserts \(\gamma_t\ge\lfloor1+\avg\rfloor\). Conjecture 269 asserts
\begin{equation}\label{eq:conjecture}
\gamma_t\ge\lceil1+\avg\rceil
\end{equation}
when \(G\) is \(C_4\)-free. Here
\(C_4\)-free forbids a four-cycle even if it has chords. We put
\(\Delta(G)=\avg-(\gamma_t-1)\), so a violation of the ceiling
inequality is exactly \(\Delta(G)>0\).

\begin{theorem}\label{thm:main}
\leavevmode
\begin{enumerate}
\item Every graph in the stated domain satisfies \(\avg<\gamma_t\).
In particular Conjecture 268 holds.
\item Conjecture 269 is false. Every \(C_4\)-free counterexample has
\(\gamma_t=r=4\) and contains a triangle and a vertex of degree 2.
\item Over connected \(C_4\)-free graphs,
\(\Delta(G)<1/30\), with supremum \(1/30\).
Equivalently \(\avg<\gamma_t-29/30\) is strict and sharp.
\item The smallest order is 170, with exactly three nonisomorphic
counterexamples of that order, of sizes 271, 272, and 273.
\end{enumerate}
\end{theorem}

The conjecture resolutions and the structural exclusion of larger
total domination numbers are analytic. Assertions (3) and (4) use
exact arithmetic after the analytic reduction to four dominators.

\section{Spanning trees and Conjecture 268}\label{sec:268}

The following argument gives in one place the known radius bound
and the equality information we require. It follows the spanning
tree approach of DeLaVi\~na et al. \cite[Lemmas 2--3 and
Theorems 3--4]{dlpww}. Component-count preservation for a prescribed
minimum total dominating set also appears in \cite[Lemma 3.1]{ma}.

\begin{lemma}\label{lem:radius}
If \(D\) is a minimum total dominating set of size \(t\) and \(G[D]\)
has \(c\) components, then
\[
\rad(G)\le \lfloor t/2\rfloor+c\le 2\lfloor t/2\rfloor.
\]
If \(\rad(G)=t\), then \(t=2k\), every minimum total dominating set
induces \(kK_2\), and \(C\) contains two adjacent vertices.
\end{lemma}

\begin{proof}
Take a spanning tree of each component of \(G[D]\) and an edge from
each vertex outside \(D\) to a chosen neighbor in \(D\). This is a
spanning forest, and it can be extended to a spanning tree \(R\) of
\(G\). Its restriction to \(D\) has exactly the original components.
The set \(D\) remains total dominating. It is still minimum, since
any total dominating set of a spanning subgraph also works in \(G\).

For each component \(K\) of \(R[D]\), its closed neighborhood in
\(R\) is a connected subtree of diameter at most \(|K|+1\).
It intersects a diametral path in at most \(|K|+2\) vertices.
These subtrees cover the path, so \(\diam(R)+1\le t+2c\).
Also \(c\le\lfloor t/2\rfloor\), since each component has at least
two vertices. Using the tree radius formula
\(\rad(R)=\lceil\diam(R)/2\rceil\) and the monotonicity of distances
under adding edges gives the assertion.

In the equality case \(t\) is even, \(c=t/2\), and all components
of \(G[D]\) are edges. Also \(\rad(R)=t\) and the diameter bound
forces \(\diam(R)=2t-1\). The centers of an odd-diameter tree are
adjacent \cite{jordan}. Both have eccentricity at most \(t\) in
\(G\), so both are centers of \(G\).
\end{proof}

For any center pair \(d(u,v)\le r\). If \(r<\gamma_t\), this proves
\(\avg<\gamma_t\). When \(r=\gamma_t\), Lemma~\ref{lem:radius}
provides an adjacent pair in \(C\), of distance \(1<r\). Averaging
then gives the strict inequality again. The one-center convention
is immediate from \(\gamma_t\ge2\). Taking the floor of
\(1+\avg<1+\gamma_t\) proves Conjecture 268. The transfer of
radius-preserving tree centers is also useful for ordinary
domination \cite{ordinary}.

\section{Explicit counterexamples}\label{sec:families}

For positive integers \(t,s\), begin with four vertices \(a_1,b_1,a_2,b_2\)
and edges \(a_1b_1,a_2b_2\). Add \(t\) paths
\(a_1p_iq_ia_2\) for \(1\le i\le t\), and \(s\) paths
\(b_1u_jv_jb_2\) for \(1\le j\le s\). For each \(i\), add \(x_i\)
adjacent to \(a_1,p_i\) and \(z_i\) adjacent to \(a_2,q_i\).
All new vertices are distinct. Call the result \(H(t,s)\).
Adding two fresh leaves \(\ell_1,\ell_2\) at \(a_1,a_2\), respectively,
gives \(\Hp(t,s)\). These edge lists specify the graphs completely.
The orders are \(4t+2s+4\) and \(4t+2s+6\), respectively. The
two block types are shown in Figure~\ref{fig:construction}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.6pt,vertex/.style={circle,fill=black,inner sep=1.65pt}]
  \node[vertex,label=below left:$a_1$] (a1) at (0,2.20) {};
  \node[vertex,label=below right:$a_2$] (a2) at (6.20,2.20) {};
  \node[vertex,label=below left:$b_1$] (b1) at (0,0) {};
  \node[vertex,label=below right:$b_2$] (b2) at (6.20,0) {};
  \node[vertex,label=below:$p_i$] (p) at (1.75,2.20) {};
  \node[vertex,label=below:$q_i$] (q) at (4.45,2.20) {};
  \node[vertex,label=above:$x_i$] (x) at (.875,3.15) {};
  \node[vertex,label=above:$z_i$] (z) at (5.325,3.15) {};
  \node[vertex,label=below:$u_j$] (u) at (1.75,0) {};
  \node[vertex,label=below:$v_j$] (v) at (4.45,0) {};
  \node[vertex,label=above:$\ell_1$] (l1) at (-1.13,2.20) {};
  \node[vertex,label=above:$\ell_2$] (l2) at (7.33,2.20) {};
  \draw (a1)--(p)--(q)--(a2)--(b2)--(v)--(u)--(b1)--(a1);
  \draw (a1)--(x)--(p) (a2)--(z)--(q);
  \draw[dashed] (a1)--(l1) (a2)--(l2);
  \node[above] at (3.10,2.30) {\small \(t\) copies};
  \node[above] at (3.10,.10) {\small \(s\) copies};
\end{tikzpicture}
\caption{The two types of repeated blocks between the four shared hubs.
The dashed leaf edges occur only in \(\Hp(t,s)\).}
\label{fig:construction}
\end{figure}

\begin{theorem}\label{thm:properties}
For \(t,s\ge1\), both graphs are simple, connected, and \(C_4\)-free and
have total domination number \(4\). The graph \(H(t,s)\) is 2-connected.
\end{theorem}

\begin{proof}
Simplicity follows from the edge lists. One path of each kind together
with the two initial edges forms an 8-cycle. Add the other three-edge
paths and then the two-edge paths through \(x_i,z_i\). Each added path
has distinct old endpoints and fresh internal vertices. Deleting any
one vertex from the enlarged graph leaves the old graph connected, or
leaves it intact when the deleted vertex is new. Every surviving
segment of the added path is still attached to an old endpoint.
This proves 2-connectivity by induction. Adding leaves gives a
connected graph.

Before the \(x_i,z_i\) are added, a cycle avoiding the initial two
edges uses two paths between the same pair of hubs and has length 6.
All others use both initial edges and have length~8. In
\(H(t,s)\), a cycle using \(x_i\) and the edge \(a_1p_i\) is the triangle
on those vertices. Otherwise its segment \(a_1x_ip_i\) can be replaced
by \(a_1p_i\). The same argument applies to \(z_i\). For a cycle other
than one of the added triangles, all the replacements preserve
distinctness of the surviving vertices and produce a simple cycle.
Indeed, each replacement edge is distinct and cannot already be on
the cycle. Thus a nontriangle cycle has length at least 6. The leaves
are on no cycle.

The open neighborhoods of the four hubs form a partition of the
vertex set in both graphs. The hubs therefore totally dominate.
Every total dominating set must meet all four parts in order to
dominate the four hubs, so it has size at least 4.
\end{proof}

\subsection{Center distances and the witnesses}

Write \(A_i=(p_i,x_i,q_i,z_i)\), \(B_j=(u_j,v_j)\).
In \(H\), deleting the hubs leaves exactly these blocks. Between hubs,
a three-edge path has weight 3 and a hub edge has weight 1. The
triangular detours cannot improve those distances. Thus
\[
 d(a_1,a_2)=d(b_1,b_2)=3,\qquad
 d(a_i,b_i)=1,\qquad d(a_i,b_{3-i})=4.
\]
In the vertex orders displayed above, the shortest lengths to first
reach the two hubs of the block are
\[
 \begin{array}{c|l}
  A_i\text{ to }(a_1,a_2)&(1,2),(1,3),(2,1),(3,1)\\
  B_j\text{ to }(b_1,b_2)&(1,2),(2,1)
 \end{array}
\]
Write the corresponding length as \(\lambda(v,h)\). Between distinct
blocks the distance is
\begin{equation}\label{eq:viahubs}
 d(v,w)=\min_{h,k}\bigl\{\lambda(v,h)+d(h,k)+\lambda(w,k)\bigr\},
\end{equation}
where each hub ranges over the two of its own block. The first and last
hubs on a path give the lower bound, and concatenating paths for a
minimizing pair gives a walk attaining the upper bound. Within a block,
take the smaller of the minimum in \eqref{eq:viahubs} and the distance
along the internal path. For a block vertex and a fixed hub \(k\), use
\(\min_h \{\lambda(v,h)+d(h,k)\}\).

These rules give the frequency vectors in Table~\ref{tab:distances}.
For example, the four rows of the \(A_i\)-to-\(B_j\) matrix are
\((3,4),(3,4),(4,3),(4,3)\), so each such block pair gives four
distances 3 and four distances 4.
All distances in \(H\) are at most 4. Each block vertex has a vertex
at distance 4 in every block of the other kind, and the hub pairs
\(\{a_1,b_2\},\{a_2,b_1\}\) are at distance 4. Thus every eccentricity
in \(H\) is 4, so its radius is 4 and \(C=V(H)\).

The leaves in \(\Hp\) preserve distances between the original vertices.
Every block vertex and each of \(a_1,a_2\) is within 3 of both \(a\)-hubs,
so these vertices retain eccentricity 4. Each \(b_i\) has distance 5
from the opposite leaf, and \(d(\ell_1,\ell_2)=5\). No distance exceeds
5. Thus \(\Hp\) also has radius 4, and its center is the set of all
block vertices and the two \(a\)-hubs.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}lcc@{}}
\toprule
Pairs counted per block choice & Number of choices & Counts at distances \(1,2,3,4\)\\
\midrule
Within one \(A\) block & \(t\) & \((3,2,1,0)\)\\
Between distinct \(A\) blocks & \(\binom t2\) & \((0,8,6,2)\)\\
Within one \(B\) block & \(s\) & \((1,0,0,0)\)\\
Between distinct \(B\) blocks & \(\binom s2\) & \((0,2,2,0)\)\\
Between \(A\) and \(B\) blocks & \(ts\) & \((0,0,4,4)\)\\
The \(a\)-hubs to an \(A\) block & \(t\) & \((4,2,2,0)\)\\
The \(a\)-hubs to a \(B\) block & \(s\) & \((0,2,2,0)\)\\
The pair \(\{a_1,a_2\}\) & \(1\) & \((0,0,1,0)\)\\
\midrule
The \(b\)-hubs to an \(A\) block & \(t\) & \((0,4,2,2)\)\\
The \(b\)-hubs to a \(B\) block & \(s\) & \((2,2,0,0)\)\\
Remaining hub pairs & \(1\) & \((2,0,1,2)\)\\
\bottomrule
\end{tabular}
\vspace{.35\baselineskip}
\caption{Unordered center pairs. The first eight rows apply to both
graphs. The last three apply to \(H\) only.}
\label{tab:distances}
\end{table}

Taking the scalar product of each row with \((-2,-1,0,1)\) and
applying its multiplicity gives \(S-3M\). With
\(Q=4ts-s^2-3t^2\), the resulting exact sums are
\begin{align}
 S(\Hp)&=3\binom{4t+2s+2}{2}+Q-15t-3s, \label{eq:plus}\\
 S(H)&=3\binom{4t+2s+4}{2}+Q-17t-9s-2. \label{eq:ordinary}
\end{align}
Since \(\gamma_t=4\), either graph violates \eqref{eq:conjecture}
exactly when its \(S-3M\) is positive. In that case \(3< S/M\le4\),
so the right-hand side is 5. In particular,
\[
 \begin{array}{lrrrrrr}
   \text{Graph}& |V| & |E| & |C| & M & S & S-3M\\ \hline
   \Hp(21,40)&170&271&166&13695&41087&2\\
   H(35,62)&268&433&268&35778&107340&6
 \end{array}
\]
These substitutions give the two promised counterexamples. Along
\(s=2t\), the excesses are \(t(t-21)\) and \(t(t-35)-2\), respectively.
They are positive for \(t\ge22\) in \(\Hp\) and \(t\ge36\) in \(H\).
The orders increase, and for both sequences \(S/M\to97/32\).

There is a planar embedding of either family. Start with a
quadrilateral on the four hubs. Replace each of two opposite sides
by the parallel three-edge routes drawn in a thin strip along that
side. Each triangle can be inserted in a thin region alongside its
designated edge. Adding the two leaves also preserves planarity.

For a second limiting sequence put \(t=4m,s=7m\). Then
\(w=2t+s=15m\), \(Q=w^2/15\), and in either family
\(M=2w^2+O(w)\). The excess \(S-3M=Q+O(w)\) is positive for all
sufficiently large \(m\). Thus \((S-3M)/M\longrightarrow 1/30\).

\section{Structure of every violation}\label{sec:structure}

Suppose \(\avg>\gamma_t-1\). Since \(\avg\le r\le\gamma_t\),
Lemma~\ref{lem:radius} forces \(r=\gamma_t=2k\). Fix a minimum
total dominating set \(D\) and write \(G[D]=e_1\cup\cdots\cup e_k\)
as an induced matching. Define the quotient \(H_D\) on these edges
by joining \(e_i,e_j\) when \(d_G(e_i,e_j)\le3\), where the distance
between two edges is the minimum between their endpoints.
The closed neighborhoods of the edges cover \(G\). Overlap makes
two edges have distance at most 2, and an edge across two
neighborhoods makes their distance at most 3. A separation of the
quotient would therefore separate \(G\), so \(H_D\) is connected.

\begin{lemma}\label{lem:quotient}
For any spanning tree \(T\) of \(H_D\),
\(\rad(G)\le2\diam(T)+2\). At \(\rad(G)=2k\), every choice of
shortest connectors for \(T\) forms a path on \(4k-2\) vertices
together with the matching edges. Each connector has length 3,
its internal vertices lie outside \(D\), and the internal vertex
sets are disjoint. The quotient is a path or a cycle.
\end{lemma}

\begin{proof}
For the radius bound, make an abstract tree by replacing each
vertex of \(T\) by its matching edge and each tree edge by a
shortest connector of length 2 or 3. Use separate internal
copies even if their images in \(G\) coincide. Add a leaf copy
of every vertex outside \(D\) at a chosen neighbor in \(D\).
The resulting tree maps onto \(G\) with all edges preserved.
A longest path in the tree has endpoints among the matching
vertices and added leaves. Traversing \(q\) quotient links
uses at most \(3q+(q+1)+2=4q+3\) edges. Taking its radius bounds
the eccentricity of the image of a tree center in \(G\).
This gives the claimed inequality.

For equality, take the actual union \(K\subseteq G\) of the
chosen connectors and \(G[D]\). It is connected with
\(|V(K)|\le2k+2(k-1)=4k-2\). Take a spanning tree \(R\) of \(K\)
and attach the remaining vertices as leaves at neighbors in
\(D\), obtaining a spanning tree \(R'\) of \(G\). Then
\[
4k-1\le \diam(R')\le \diam(R)+2\le |V(K)|+1\le4k-1.
\]
Here the first step follows from \(\rad(R')\ge\rad(G)=2k\).
Equality in the order count gives length 3 and two fresh internal
vertices for every connector. The union \(K\) has \(4k-3\) edges,
so is a tree, and its diameter \(4k-3\) certifies it is a path.
At an edge of \(D\), any two incident connectors attach to its
different endpoints, since an endpoint already has its matching
edge in this path. In particular \(T\) has maximum degree 2.
Three quotient edges incident to one vertex would be an acyclic
star and extend to a spanning tree, which is impossible. The
alternative follows from connectedness.
\end{proof}

Every quotient edge belongs to some spanning tree; hence all its
edge distances are exactly 3. Other pairs have distance at least
4. In particular the sets \(V_i=N_G[e_i]\) partition \(V(G)\),
and any cross-edge joins adjacent quotient clusters. At a
degree-two quotient vertex \(e_i=a_i b_i\), label the endpoints
so that incoming connectors attach at \(a_i\) and outgoing ones
at \(b_i\). These orientations hold for \emph{all} cross-edges.
To see this, fix a connector for one of the two links. Any
cross-edge of the other link gives a shortest connector via
any incident hub of its crossing endpoint. The two links extend
together to a tree, and the path condition forbids them attaching
at the same hub. This also forbids a common neighbor of \(a_i\)
and \(b_i\) from making a crossing edge.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.55pt,dot/.style={circle,fill=black,inner sep=1.45pt}]
\node[dot,label=above:$e_1$] (P1) at (0,1.0) {};
\node[dot,label=above:$e_2$] (P2) at (1.0,1.0) {};
\node[dot,label=above:$e_{k-1}$] (P3) at (3.15,1.0) {};
\node[dot,label=above:$e_k$] (P4) at (4.25,1.0) {};
\draw (P1)--(P2) (P3)--(P4);
\draw[dotted] (P2)--(P3);
\node at (2.125,-.02) {Path quotient};
\node[dot,label=above:$e_1$] (C1) at (6.5,1.85) {};
\node[dot,label=above:$e_2$] (C2) at (8.8,1.85) {};
\node[dot,label=below:$e_3$] (C3) at (8.8,.54) {};
\node[dot,label=below:$e_k$] (C4) at (6.5,.54) {};
\draw (C1)--(C2)--(C3) (C4)--(C1);
\draw[dotted] (C3)--(C4);
\node at (7.65,-.02) {Cycle quotient};
\end{tikzpicture}
\caption{Longer path and cycle quotients. Each vertex represents a
matching edge, and each link lifts to a three-edge connector. Dotted
runs indicate the intermediate links.}
\label{fig:quotient}
\end{figure}

\subsection{Path quotients}

Assume \(H_D=P_k\), \(k\ge3\), with clusters in order. For an
internal \(i\), put the earlier clusters and the exclusive
neighbors of \(a_i\) on the left of \(e_i\), and the later
clusters and exclusive neighbors of \(b_i\) on the right.
Include \(a_i\) and \(b_i\) in the left and right sides,
respectively. A four-cycle would be formed by an edge joining the
two exclusive parts within \(V_i\), or by an edge from a common
neighbor to one of those parts. Thus every path from the left
to the right must pass through \(a_i\) before reaching \(b_i\).
A common neighbor allows a two-step passage instead of the edge,
but never shortens a geodesic. Therefore
\begin{equation}\label{eq:separator}
d(u,v)=d(u,a_i)+1+d(b_i,v)
\end{equation}
for \(u\) on the left and \(v\) on the right: a path gives the
lower bound, and a concatenated walk gives the upper bound.

Use a path from Lemma~\ref{lem:quotient}, with matching edges
in quotient order and connectors \(b_i p_i q_i a_{i+1}\).
If \(k=2m+1\), the left hub of the middle matching edge,
\(a_{m+1}\), is within \(2k-2\) of all left matching endpoints
along this path, and hence within \(2k-1\) of all left vertices.
Its common neighbors are at distance 1. Radius \(2k\) gives a
right-hand witness \(z\) with \(d(a_{m+1},z)\ge2k\). For a vertex
in an earlier cluster, its distance to \(a_{m+1}\) is at least
2, so \eqref{eq:separator} excludes it from the center. Reflecting
the argument gives \(C\subseteq V_{m+1}\), where all distances
are at most 3.

If \(k=2m\ge4\), the middle connector vertices \(p_m,q_m\) are
adjacent. The distance along the path from \(p_m\) to any matching
endpoint on its side is at most \(2k-2\), and to any on the far
side at most \(2k-1\). Its eccentricity is \(2k\) and the far side
contains a witness \(z\) at that distance. Thus \(d(b_m,z)\ge2k-1\).
Equation \eqref{eq:separator} at \(i=m\) rules out earlier clusters,
since their vertices are at distance at least 2 from \(a_m\).
Reflection using \(q_m\) rules out the later clusters. Hence
\(C\subseteq V_m\cup V_{m+1}\). Across these two clusters the
distance is at most \(2+3+2=7\le2k-1\), and within one at most 3.
This excludes a positive excess in both parity cases.

\subsection{Cycle quotients}

Suppose \(H_D=C_k\), \(k\ge3\). Each pair of quotient edges lies
in a common spanning tree. Thus the full system of connectors has
pairwise disjoint internal vertices and uses different endpoints
at every matching edge. The lifted cycle \(L\) has length \(4k\).
Its positions in cyclic order are \(a_i,b_i,p_i,q_i\), where
\(q_i\in V_{i+1}\). Any cycle vertex whose antipode on \(L\) is
outside \(D\) is within \(2k-1\) of all of \(D\). It is therefore
central. For odd \(k\) this includes all of \(D\), and for even
\(k\) it includes \(p_i,q_i\) for every \(i\). In either case
\(n_i=|C\cap V_i|\ge2\).

Within a cluster, distances are at most 3. At cyclic quotient
distance \(j\), matching endpoints on the lifted cycle are within
\(4j+1\), so two cluster vertices are within \(4j+3\).
For \(j<\lfloor k/2\rfloor\) this gives at most \(2k-1\).
In the remaining cluster pairs, center distances are bounded by
\(2k\), with excess at most 1. Every cluster has at most two
farthest clusters, so \(2n_i n_j\le n_i^2+n_j^2\) bounds their
total positive contribution by \(\sum_i n_i^2\).
For \(k\ge4\) we obtain
\[
S-(2k-1)M\le
\sum_i n_i\bigl(-(k-3)n_i+(k-2)\bigr)\le0.
\]
The last step uses \(n_i\ge2\). For \(k=4\) the middle expression
can vanish, which suffices. The central connector edges also give
strict negative terms from nearer clusters.

For \(k=3\), split \(C\) into \(D\) and the remaining core with
cluster sizes \(r_i\) and total \(r_0\). On the 12-cycle, the
three matching-edge pairs have distance 1, three other hub pairs
have distance at most 3, six at most 4, and three at most 5.
Their total excess relative to 5 is at most \(-24\). A remaining
vertex is adjacent to a hub and its distances to the six hubs
are bounded, in a suitable order, by \(1,2,4,5,5,6\). Its
aggregate excess against the hubs is at most \(-7\).
Within the remaining core the excess is at most
\[
\sum_{i<j}r_i r_j-2\sum_i\binom{r_i}{2}
=r_0+\tfrac12 r_0^2-\tfrac32\sum_i r_i^2\le r_0.
\]
The total is at most \(-24-6r_0\). This completes the cycle case.

\subsection{The remaining small quotients}

If \(k=1\), a dominating edge \(uv\) has at most one common
neighbor in a \(C_4\)-free graph. When \(r=2\), both exclusive
neighbor sets are nonempty. A four-cycle would be formed by
any edge between the exclusive sets or from either to a common
neighbor. Thus each exclusive vertex has an opposite exclusive
vertex at distance 3, while \(u,v\) and their common neighbor,
if present, are centers. The centers form a clique, so
\(\avg\le1\). When \(r=1\), all centers are universal and the
same bound holds. Consequently a violation requires \(k=2\),
that is \(\gamma_t=r=4\).

\section{The four-dominator case}\label{sec:extremal}

Assume \(G\) is \(C_4\)-free and \(\gamma_t=r=4\). Use the
matching \(D=\{a_1,b_1,a_2,b_2\}\) and the two clusters of
Lemma~\ref{lem:quotient}. On each side, separate the exclusive
neighbors of the two hubs and their common neighbors. Call the
four exclusive parts \(A_1,B_1,A_2,B_2\), in that order.
Every exclusive part has induced maximum degree one, because
two neighbors of one of its vertices would make a four-cycle
through the hub. Edges between the two exclusive parts of the
same side, or between the common and exclusive neighbors, also
form four-cycles. The common-neighbor set has size at most one.
There are no hub-to-opposite-side edges, since the two matching
edges have distance 3.

A cross-edge at a common neighbor would put all four hubs
within distance 2 of its opposite endpoint, contradicting \(r=4\).
Thus a common neighbor has exactly the two hub neighbors. No
exclusive vertex has two cross-neighbors. If they have the same
hub, they form a four-cycle with that vertex and the hub. If
they have different hubs, all four hubs are within 2 of that
vertex and its eccentricity is at most 3. The cross-edges
therefore form a single matching.

Every cross-matched vertex is central, since all four hubs
are within distance 3. Any other central exclusive vertex
must have a cross-matched neighbor in its own part. Otherwise
it and its possible within-part mate form a branch attached to
its hub alone. A vertex at distance at least 4 from the hub
then has distance at least 5 from the branch vertex. The
remaining central exclusive vertices are therefore degree-two
triangle partners of cross-matched vertices.

\subsection{Counting the central core}

Index a cross-matching edge by the row of its left hub and
column of its right hub. The counts for types \(11,12,21,22\)
are \(a,b,c,d\). In each type count the left and right
triangle partners separately:
\[
\begin{array}{c|c|cc}
\text{type}&\text{matched pairs}&\text{left partners}&\text{right partners}\\ \hline
11&a&x_{11}&z_{11}\\
12&b&x_{12}&w_{12}\\
21&c&y_{21}&z_{21}\\
22&d&y_{22}&w_{22}
\end{array}
\]
Each partner count is at most its row's number of matched
pairs, since the same-part pairs are matchings. These give
eight matched blocks and eight partner blocks, covering the
central core outside the hubs and common neighbors.
Write \(X=x_{11}+x_{12}\), \(Y=y_{21}+y_{22}\),
\(Z=z_{11}+z_{21}\), \(W=w_{12}+w_{22}\),
\(J=a+b+c+d\), \(P=X+Y+Z+W\), and \(N=2J+P\).
Connectedness gives \(J\ge1\).

There are four incompatibilities:
\[
x_{11}w_{22}=x_{12}z_{21}=y_{21}w_{12}=y_{22}z_{11}=0 .
\]
For example, take a partner \(x\) of type \(11\) on the left
and a partner \(w\) of type \(22\) on the right. Their neighbor
sets are \(\{a_1,p\}\), \(\{b_2,v\}\) with \(p\) matched to
the \(a_2\)-part and \(v\) matched from the \(b_1\)-part.
The pairs \(a_1,b_2\), \(a_1,v\), and \(p,b_2\) are at distance
at least 3 by exclusivity and the matching rule. Also
\(p,v\) are neither adjacent nor have a common neighbor:
their neighbors are their own hubs, their separate cross-mates,
and the two separate triangle partners. Hence \(x,w\) are
at distance at least 5, contradicting centrality. The other
cases are relabelings.

For center-pair excess relative to distance 3, same-part pairs
contribute at most \(-1\), while same-side pairs from different
parts contribute at most zero. Across the sides, either matched
endpoint supplies a path of length at most 3 whenever its
cross-mate belongs to the other endpoint's part. All remaining
cross-pairs contribute at most 1. The baseline cross count is
\[
2ad+2bc+X(c+d)+Y(a+b)+Z(b+d)+W(a+c)+(X+Y)(Z+W).
\]
Subtract the four within-part binomial counts. The quadratic
part of the resulting upper bound, after collecting terms, is
\begin{equation}\label{eq:Q}
\begin{aligned}
Q={}&(X+Y)(Z+W)-(a+d)(b+c)-XY-ZW\\
 &-\tfrac12(a+b-c-d+X-Y)^2
  -\tfrac12(a+c-b-d+Z-W)^2 .
\end{aligned}
\end{equation}
The within-part binomials give the linear term \(N/2\).
Subtract a further \(2J\) for matched pairs (distance 1
instead of 3), and \(2P\) for partner--mate edges (1 instead
of 2) and partner-to-cross-mate pairs (2 instead of 3). If
both endpoints of a matching edge have partners, their partners
are at distance at most 3 rather than 4. Let \(o\) count these
overlaps. The core excess \(E_0\) therefore satisfies
\begin{equation}\label{eq:core}
E_0\le Q-J-\tfrac32P-o,\qquad
o\ge\sum_{\rm types}\max(0,\text{left count}+\text{right count}-\text{matched count}).
\end{equation}

\subsection{The exceptional center vertices}

The two common neighbors, when both exist, are at distance 5,
so at most one is central. Put \(h\) for the number of central
hubs and common neighbors. Every such exceptional vertex has
nonpositive aggregate excess against the core. On its own
side the \(J\) matched vertices are within 2. On the opposite
side all matched vertices are within 3, using their cross-mates.
The at most \(J\) opposite triangle partners are at distance
at most 4 since both vertices are central. The same-side
partners give no positive contribution. Within a side the
central exceptional vertices form a clique. The two side
counts satisfy \(l\le3\) and \(r'\le2\) after reflection.
Their total pair excess \(\eta\) obeys
\[
\eta\le lr'-2\binom l2-2\binom{r'}2\le1,\qquad
\eta=0\quad\hbox{if }h\le1 .
\]

If there are no central triangle partners then \(Q\le0\)
by \eqref{eq:Q}, so \(S-3M\le -J+1\le0\). Therefore every
violation contains a triangle partner, which supplies a
triangle and a vertex of degree 2. This proves the stated
girth, bipartite, and minimum-degree conclusions.

\section{The sharp quantitative bound}\label{sec:sharp}

\begin{lemma}\label{lem:quadratic}
For the compatible nonnegative parameters above,
\(Q\le N^2/60\). On the first two support orbits in
Table~\ref{tab:orbits}, \(Q\le0\).
\end{lemma}

\begin{proof}
Each incompatibility pairs disjoint parameters, so a maximal
support chooses one from each of four pairs. The \(16\)
choices are partitioned by the eight row/column/side symmetries
as in Table~\ref{tab:orbits}. The symmetry action preserves
\eqref{eq:Q} and \(N\). One can verify the table directly by
applying row swap, column swap, and transposition to the listed
representatives. Their orbit sizes sum to 16.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cclc@{}}
\toprule
Orbit & Size & Partner variables allowed & Cones\\
\midrule
1&2&\(z_{11},w_{12},z_{21},w_{22}\)&1\\
2&2&\(z_{11},x_{12},y_{21},w_{22}\)&1\\
3&8&\(x_{11},z_{11},w_{12},z_{21}\)&2\\
4&4&\(x_{11},x_{12},z_{11},w_{12}\)&4\\
\bottomrule
\end{tabular}
\caption{Maximal supports and order cones for their representatives.}
\label{tab:orbits}
\end{table}

For each type, order its allowed partner counts between zero
and its matching count. Replace the ordered quantities by
cumulative sums of nonnegative increments. For example
\(0\le z_{11}\le x_{11}\le a\) is parameterized by
\(z_{11}=u_1,\ x_{11}=u_1+u_2,\ a=u_1+u_2+u_3\).
A type with no partners has its matching count as its
single coordinate. Taking every order gives the eight
cones, each a linear image of \(\mathbb R_{\ge0}^8\).
In particular, the cone with \(x_{11}\le z_{11}\) and
\(x_{12}\le w_{12}\) is included.
Use the matrix of \(-2Q\) on the first two cones, and the
matrix of \(N^2-60Q\) on the other six.

For a real symmetric matrix \(A\), the form \(u^{\mathsf T}Au\)
is nonnegative on the nonnegative orthant if and only if
no invertible nonempty principal submatrix \(A_I\) has
\(A_I^{-1}\mathbf 1\) strictly negative componentwise.
Indeed, choose an inclusion-minimal simplex face with a
negative minimum. The minimizer \(u\) is interior and
satisfies \(A_Iu=\lambda\mathbf 1\), with \(\lambda<0\).
If \(A_I\) has a nonzero kernel vector \(z\), multiplying
by \(z^{\mathsf T}\) gives \(\mathbf1^{\mathsf T}z=0\).
One can then move along \(z\) to the boundary at constant
negative value, contradicting minimality. Thus
\(A_I^{-1}\mathbf1=u/\lambda<0\). Conversely a strictly
negative solution, normalized by its coordinate sum, is
a simplex vector with negative value.

The certificate reconstructs each integer matrix from the
displayed polynomial by evaluation at coordinate vectors and
their pairwise sums. It evaluates the condition just proved
on all \(8(2^8-1)=2040\) nonempty faces using exact integer
determinants and Cramer's rule. No invertible face has a
strictly negative solution. The companion independent verifier
also runs the face test without orbit compression. The tests
are reproducible with the supplied standard-library code.
\end{proof}

For any violation, the preceding reduction gives
\(\gamma_t=r=4\). Let \(E=S-3M\). Equations \eqref{eq:core}
and Lemma~\ref{lem:quadratic}, together with the exceptional
pair bounds, imply
\[
60(E-M/30)
 \le -58J-89P+60\eta-4hJ-2hP-h(h-1).
\]
This follows by expanding \(2M=(N+h)(N+h-1)\).
It is negative if \(h\le1\), since \(J\ge1\) and \(\eta=0\).
If \(h\ge2\), it is at most \(60-58-8-2=-8\).
This analytic finite step also agrees with the finite
configuration check in the reproduction archive. Hence
\(\Delta(G)<1/30\). The planar family of Section~\ref{sec:families}
with \(t=4m,s=7m\) approaches \(1/30\), proving sharpness.

\section{Minimum order and classification}\label{sec:minimum}

\subsection{An exact bounded parameter problem}

To classify all counterexamples of order at most 170,
use the positive excess condition \(E>0\). The core bound
and the exceptional bounds show that \(Q>0\), since \(J\ge1\).
Lemma~\ref{lem:quadratic} rules out the first two support
orbits. In the remaining representatives \(Y=0\) and
\(X,Z+W>0\). A partner forces its own hub to be central.
For a target other than the partner itself, a hub-to-mate
edge can replace the first step from the partner to its mate
without increasing length. For the partner itself the hub
is at distance 1. Thus \(a_1\) is central, \(a_2\) is central
if \(Z>0\), and \(b_2\) is central if \(W>0\).

There must be at least two positive bridge types. If only one
exists, relabel it as type \(11\), with \(a>0\). The quadratic
reduces to
\[
XZ-\tfrac12(a+X)^2-\tfrac12(a+Z)^2
=-a^2-a(X+Z)-\tfrac12(X-Z)^2<0.
\]
With two distinct positive types, any pair of opposite hubs
is at distance at most 4. A bridge type either directly joins
their parts or shares at least one of the two designated parts.
Indeed only one type shares neither. In either case a route of
length at most 4 follows.

Consequently, if \(b_1\) is not central, some vertex on the right
side outside \(D\) and the core is at distance at least 5 from it.
If either right hub is not central, the same applies on the left
side. The two witnesses are distinct if both are needed.
For the central hub subset \(B\subseteq D\), this proves
\begin{equation}\label{eq:order}
n\ge N+4+\mathbf 1[b_1\notin B]
+\mathbf 1[\{a_2,b_2\}\not\subseteq B].
\end{equation}
Any central common neighbor contributes at most zero against the
core. Its incident hub subset on its side includes at least one
central hub, by \(X>0\) and \(Z+W>0\).
The pair contributions with other exceptional vertices are at
most \(-2+1+1=0\). We may omit its terms from the upper bound
for \(E\), keeping \eqref{eq:order}.

The four hub--core upper bounds \(g_v\), obtained from paths
of lengths \(1,2,3,4\) through the hubs and cross-mates, are
\[
\begin{aligned}
g_{a_1}&=-3(a+b)-2X-(c+d+Y)+z_{21}+w_{22},\\
g_{b_1}&=-3(c+d)-2Y-(a+b+X)+z_{11}+w_{12},\\
g_{a_2}&=-3(a+c)-2Z-(b+d+W)+x_{12}+y_{22},\\
g_{b_2}&=-3(b+d)-2W-(a+c+Z)+x_{11}+y_{21}.
\end{aligned}
\]
For example, from \(a_1\) there are \(a+b+X\) same-hub
neighbors at distance 1 and \(c+d+Y\) in the other left group
at distance 2. The \(a+b\) right-side matches connected to
the \(a_1\)-part are within distance 2. Other right matches
and right partners of types \(11,12\) are within distance 3.
Only \(z_{21}+w_{22}\) may contribute \(+1\). The other three
formulas are the corresponding relabelings.

Among hubs in \(B\), a same-side pair contributes \(-2\).
An opposite pair contributes 0 if its type is present and
1 otherwise. These distances are exactly 3 and 4 respectively:
the cross-edge route realizes distance 3 precisely for a
present type, and the two-type argument above covers the
other pairs. Let their sum be \(\theta_B\).
Using the lower bound \(o_0\) for \(o\) from \eqref{eq:core},
we get the exact necessary test
\begin{equation}\label{eq:feasible}
 Q-J-\tfrac32P-o_0+\sum_{v\in B}g_v+\theta_B\ge1 .
\end{equation}
The left side is an integer or half-integer upper bound on
the integer \(E\).

The included finite certificate enumerates the nonnegative
integers in the two remaining supports subject to the partner
capacity bounds, the hub implications, \eqref{eq:order} with
right side at most 170, and \eqref{eq:feasible}. In particular
\(2J+P\le166\) and \(P\ge2\), so \(J\le82\).
The implementation uses integer arithmetic on twice
\eqref{eq:feasible}. For fixed \(a,b,c,d\), let \(P_*\) be the
smaller of \(166-2J\) and the sum of the partner capacities.
Bound \(2Q\) by the smaller of \(\lfloor(2J+P_*)^2/30\rfloor\)
and \(2\max X(Z+W)-2(a+d)(b+c)\), dropping the nonpositive
squares and \(-2ZW\). The maximum is over the remaining
capacities and \(X+Z+W\le P_*\). Fixing \(X\) further
allows subtraction of the first square and use of the
largest feasible \(Z+W\). The forced hub \(a_1\) contributes
at most \(-3(a+b)-2X-d\). At least one of the two right
hubs is forced, with contribution bounded by the larger of
\(-3(a+c)-d-2\) and \(-3(b+d)-c-2\), as follows from the
hub formulas and the positive partner count there.
Other hub terms are nonpositive and \(\theta_B\le1\).
At either pruning step, \(-2J-3P\) is bounded above using
the smallest possible \(P\); the overlap term can be
dropped. A remaining state is then tested with the full
expression \eqref{eq:feasible} against the order bound.
The companion archive contains the runnable enumeration and
all survivors. This is an exhaustion of the necessary
parameter region, rather than graph generation up to order 170.

Up to the quotient symmetries, the only surviving parameters are
\[
\begin{array}{c|c|c|c|r}
(a,b,c,d)&(x_{11},z_{11})&\text{other partners}& B
&\text{upper excess}\\ \hline
(21,0,0,40)&(21,21)&0&\{a_1,a_2\}&2\\
(22,0,0,38)&(22,22)&0&\{a_1,a_2\}&4 .
\end{array}
\]
In both rows the lower bound in \eqref{eq:order} is 170.
The first row is realized by \(\Hp(21,40)\).

\subsection{Reconstructing the graphs at order 170}

In either row, the 164 core vertices and four hubs leave
exactly two vertices. These are the required distance-five
witnesses for \(b_2\) and \(b_1\) on opposite sides. The witness
for \(b_2\) cannot be attached to \(b_1\): the type \(22\)
bridges give \(d(b_1,b_2)=3\). It cannot be a common neighbor
for the same reason. It is therefore an exclusive neighbor
of \(a_1\). All the other vertices in that part have their
within-part neighbor already fixed by the saturated partner
counts. The extra vertex has no cross-edge, since it is
noncentral. Thus it is a leaf at \(a_1\). By reflection the
other is a leaf at \(a_2\).

The reconstruction gives \(\Hp(a,d)\), with possible extra
edges only within \(U=\{u_j\}\) or \(V=\{v_j\}\) of its
type \(22\) bridges. Each added set is a matching. The same
index pair \(\{i,j\}\) cannot occur in both, since the two
new edges and the bridge edges \(u_i v_i,u_j v_j\) would be
a four-cycle. Conversely these conditions suffice. A
four-cycle using \(u_i u_j\) would need a three-edge route
between its endpoints avoiding that edge. Inspecting their
remaining neighbors \(b_1,v_i\) and \(b_1,v_j\) shows that
the only possible route uses \(v_i v_j\); the case of a new
edge in \(V\) is symmetric.

For any fixed vertex outside \(U\cup V\), its original
distance is constant on \(U\) and on \(V\) separately.
Those distances are unchanged by the extra edges. To see
this for the full distance function, it differs by at most
one across every original edge and by zero across every
new edge, so it still lower-bounds every new path length.
The former eccentricity-four witnesses for vertices of
\(U\cup V\) in the other path family remain at distance
four. Consequently the radius and center are unchanged.
The four hubs' disjoint neighborhoods continue to give
\(\gamma_t=4\).

An edge \(u_i u_j\) lowers the center sum by exactly 3:
the pairs \(\{u_i,u_j\},\{u_i,v_j\},\{u_j,v_i\}\)
each decrease by one. Indeed, original distances within
one group \(U\) or \(V\) are 2 for distinct vertices, and
across groups they are 1 for a bridge pair and 3 for
different indices. A new length-two path between unmatched
indices must use one of the two within-group edges incident
with the bridge endpoints. The same index pair cannot be
used by both new matchings, so these decreases are disjoint.
Edges in \(V\) have the symmetric effect.

For the first parameter row only the graph without any added
edge still has positive excess. For the second row one may
add at most one edge. All single-edge choices are isomorphic
by permuting the type \(22\) routes and reflecting the two
sides of the construction. Thus the three graphs, with
271, 272, and 273 edges, are pairwise nonisomorphic and
exhaust the minimum order. Their excesses are \(2,4,1\).
The third graph is also planar: draw its added edge in the
face between the first two parallel \(b\)-side routes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.55pt,dot/.style={circle,fill=black,inner sep=1.45pt}]
\node[dot,label=left:$b_1$] (b1) at (0,.70) {};
\node[dot,label=right:$b_2$] (b2) at (7,.70) {};
\node[dot,label=above:$u_1$] (u1) at (2,1.40) {};
\node[dot,label=below:$u_2$] (u2) at (2,0) {};
\node[dot,label=above:$v_1$] (v1) at (5,1.40) {};
\node[dot,label=below:$v_2$] (v2) at (5,0) {};
\draw (b1)--(u1)--(v1)--(b2)--(v2)--(u2)--(b1);
\draw[dashed] (u1)--(u2);
\end{tikzpicture}
\caption{The extra edge in the 273-edge minimum-order graph.
Only two of the \(38\) type-\(22\) routes are shown.}
\end{figure}

\section{Consequences and further questions}

The regular case combines the minimum-degree statement with the
small degrees. A connected 1-regular graph is \(K_2\). A connected
2-regular graph is a cycle. Of the four-cycle-free cycles, \(C_3\)
has center mean 1 and total domination number 2, and cycles of length
at least 5 are covered by the girth statement. Connectivity at least
three implies minimum degree at least three. The construction shows
that planarity, even together with 2-connectivity and
self-centeredness, permits violations. The 170-vertex witnesses
include a planar member, and the sharpness sequence can be chosen
planar. The order and quantitative bounds thus also apply sharply
within the connected planar four-cycle-free class.

The proof of Conjecture 268 gives a strict bound without the
four-cycle restriction. Determining the largest possible real
excess in that wider class is a separate problem. The classification
given here concerns minimum order. It leaves open the classification
of larger graphs whose excess is close to the supremum.

\section*{Code and data availability}

The \href{https://github.com/V0idream/ai-math-research/commit/eb6cef59f9f677ded9986d67c4b3ef5f830619a9}{pinned fourth-round record}
contains the upstream certificate. The
\href{https://github.com/V0idream/ai-math-research/commit/015a6a3bcca53db5998133286cdcb19ed40f3768}{pinned first independent audit}
records the original construction checks. The repository is private.
The reproduction archive accompanies this manuscript and contains the
necessary graph data, exact verifiers, proof audit, and instructions
for offline execution using Python's standard library. The enclosed
verification logs state the commands and actual scopes. The
conjecture resolutions themselves can be checked without code.

\section*{Contributions and AI use}

Qirui Zhu and Jiayuan Wang used AI systems in the research and
prepared the results for submission. Jiayuan Wang coordinated the
work, checked the three explicit 170-vertex counterexamples with a
separate program, and proposed the matching-edge quotient radius
argument and the spanning-tree equality structure used in
Section~\ref{sec:structure}. Gemini developed the graph families,
the conjecture proofs, and the successive structural and extremal
arguments and certificate programs across four rounds. OpenAI Codex
independently audited the proofs and the finite calculations,
implemented separate verification, and prepared this manuscript.
The manuscript was primarily AI-generated. The results are submitted
for independent expert review.

\bibliographystyle{amsplain}
\bibliography{references}
\section*{Author information}

\noindent\textbf{Qirui Zhu}, Independent Researcher\\
\href{mailto:2025214823@mail.hfut.edu.cn}{2025214823@mail.hfut.edu.cn}\quad
ORCID \href{https://orcid.org/0009-0002-9611-2834}{0009-0002-9611-2834}

\smallskip
\noindent\textbf{Jiayuan Wang}, Independent Researcher (corresponding author)\\
\href{mailto:momentumofdreams@gmail.com}{momentumofdreams@gmail.com}\quad
ORCID \href{https://orcid.org/0009-0006-6038-9961}{0009-0006-6038-9961}

\end{document}